\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\HS}{\mathrm{HS}}
\allowdisplaybreaks
\title{Additive bandwidth and temporal-mode-rank costs in coherent two-photon cascade capture}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\ \href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{25 December 2026\quad Public research draft}
\begin{document}
\maketitle
\begin{abstract}
We consider the exact normalized indistinguishable-photon target of a lossless unidirectional Markov ladder with identical carrier frequencies and fixed positive intermediate and upper amplitude decay rates $a,b$. Optimal unlimited-resource capture by time reversal is known. We instead determine the joint leading cost of imposing a hard single-photon detuning band $[-B,B]$ on both legs and limiting the symmetric input to at most $r$ temporal modes. With $\eta=b/(2a)-1\ne0$, the optimal capture probability satisfies
\[
 1-P_{B,r}=\frac{2b}{\pi B}
 +\frac{16\eta^2}{3\pi^4(1+\eta)^3r^3}
 +o(B^{-1}+r^{-3})
\]
along every joint limit $B,r\to\infty$. The two costs are additive, not merely bounded by their maximum and sum. A Bessel boundary problem gives the rank spectrum, while the discontinuity on the temporal axes is a separable rank-one term: removing it leaves a kernel with a square-integrable weak derivative. A rank-two perturbation and frequency-tail estimate then control the coupled crossover. The exceptional product case $b=2a$ pays only the bandwidth loss for every $r\ge1$. The theorem does not assume that photons are distinguishable or count marginal transmission twice, and it is limited to the ideal coherent normalized input problem, not hardware or an arbitrary delayed mirror.
\end{abstract}
\section{Physical comparator and the competing resources}
Time-ordered emission in a three-level ladder produces temporally correlated photons; actual microwave cascade mode correlations have been investigated experimentally \cite{gas}. Valipour, Sarbicki, S\l owik and Dabrowska \cite{val} derive the exact optimal time-reversed wavepacket for indistinguishable photons in the unidirectional input-output model (their Eq.~(21), and Appendix A for the absorption overlap). We use that normalized target in the degenerate-carrier case rather than claiming time-reversal optimality as new. Their comparison of shaped Gaussian families with the ideal state does not impose an exact joint hard-band and Schmidt-rank budget. The decision here is whether improving bandwidth can also remove the leading missing-mode penalty, or whether the two imperfections must independently be paid.

We fix $a=\Gamma_e/2>0$ and $b=\Gamma_f/2>0$ as the intermediate and upper amplitude decay rates of a single addressed Markov channel, without other loss, delay or detuning difference. In emission time coordinates $t,u>0$, the normalized symmetric target is
\begin{equation}
 \Psi(t,u)=c\exp[-b\min(t,u)-a|t-u|],
 \qquad c=\sqrt{2ab}.
 \label{target}
\end{equation}
Outside the positive quadrant put $\Psi=0$. Indeed integration of its squared modulus on each ordered sector gives $c^2/(4ab)=1/2$. The corresponding input is time-reversed and conjugated, operations preserving the symmetric detuning band and rank. We work on the full real line, allowing the unavoidable temporal tails of a band-limited state outside the capture interval to count against its total normalization. We do not impose simultaneous exact temporal support and hard spectral support, which would leave no nonzero admissible state.

For a normalized symmetric wavefunction $\varphi$ the ideal population at the target time is $|\langle\Psi,\varphi\rangle|^2$. Write $A$ for the real symmetric Hilbert--Schmidt integral operator with kernel $\Psi$ on $L^2(\R)$; $\|A\|_\HS=1$. Let $P_B$ be the orthogonal Fourier projection onto $[-B,B]$ for angular-frequency detunings in the unitary convention. Define $A_B=P_B A P_B$; $P_B$ is real (commutes with conjugation), so this operator indeed has the two-leg projected symmetric kernel $(P_B\otimes P_B)\Psi$ rather than a one-leg acceptance. For any compact self-adjoint Hilbert--Schmidt operator $C$ write
\[
 e_r(C)=\inf_{\operatorname{rank}D\le r}\|C-D\|_\HS^2
       =\sum_{j>r} s_j(C)^2.
\]
Here $s_j$ are descending singular values. The spectral expansion of a real symmetric kernel attains the approximation by real symmetric eigenfunction products, allowing signs as phases. This is admissible as a pure identical-photon state of symmetric temporal-mode rank at most $r$. Conversely any admissible state has matrix rank at most $r$ by its mode expansion, so the unrestricted Hilbert--Schmidt rank inequality is a valid converse. Optimizing a scalar multiple of a normalized input gives the squared distance $1-|\langle\Psi,\varphi\rangle|^2$. Orthogonal projection in the tensor-product Hilbert space now yields the exact identity
\begin{equation}
 1-P_{B,r}=T_B+e_r(A_B),\qquad
 T_B=\| A-A_B\|_\HS^2=1-\|A_B\|_\HS^2.
 \label{loss}
\end{equation}
This is a coherent preparation-and-capture probability, not conditional heralding on passed frequencies. In particular $\max(T_B,e_r(A))\le1-P_{B,r}\le T_B+e_r(A)$, since projecting the optimal rank-$r$ approximation is feasible. These elementary inequalities alone do not determine the coefficient where the costs are comparable.

\section{Exact temporal-mode tail}
\begin{theorem}
\label{rank}
For fixed $\eta=b/(2a)-1>-1$ with $\eta\ne0$,
\[
 s_n(A)\sim\frac{4|\eta|}{(1+\eta)^{3/2}\pi^2 n^2},
 \qquad e_r(A)\sim\frac{16\eta^2}{3(1+\eta)^3\pi^4r^3}.
\]
For $\eta=0$, $A$ has rank one.
\end{theorem}
\begin{proof}
The variables $x=e^{-2at}$ and $y=e^{-2au}$, with square-root Jacobian factors for a unitary change of the one-particle Hilbert space, transform the nonzero part of $A$ into the operator on $(0,1)$ with kernel $\sqrt{1+\eta}\max(x,y)^\eta$. Indeed the factors $e^{-a|t-u|}$ and the Jacobians cancel the smaller variable, leaving the larger variable to this power. The kernel is Hilbert--Schmidt because $\eta>-1$, and its norm is one. The kernel is constant for $\eta=0$.

Consider the unscaled kernel $K(x,y)=\max(x,y)^\eta$. Every nonzero eigenvalue $\lambda$ and eigenfunction $f$ obey
\[
 \lambda f(x)=x^\eta\int_0^x f(y)\dd y+\int_x^1 y^\eta f(y)\dd y.
\]
On $0<x<1$ this gives
\begin{equation}
 (x^{1-\eta}f')'=\frac{\eta}{\lambda}f,\qquad
 \lim_{x\downarrow0} x^{1-\eta} f'(x)=0,\qquad
 f'(1)=\eta f(1).
 \label{bvp}
\end{equation}
The flux condition follows directly since $\int_0^x f$ tends to zero for $f\in L^2$. Conversely the differential equation with these conditions integrates back to the original equation: integrate from zero to get the derivative relation; the endpoint Robin condition then fixes the integration constant at $1$. Thus this is the actual integral operator's boundary problem, not a guessed self-adjoint extension.

The quadratic form of $K$ is
\[
 |\int_0^1 f|^2-\eta\int_0^1 t^{\eta-1}|\int_0^t f|^2\dd t .
\]
The integrals converge by $|\int_0^t f|^2\le t\int_0^t |f|^2$. For negative $\eta$ the form is strictly positive on nonzero functions. For positive $\eta$ it is strictly negative on the zero-integral hyperplane, hence at most one positive eigenvalue, and the constant trial gives one. Its kernel is trivial for $\eta\ne0$ by differentiating the integral equation with $Kf=0$. All but at most one nonzero eigenvalues consequently have $\mu=-\eta/\lambda>0$.

Set $\beta=(1+\eta)/2$ and $\nu=\eta/(1+\eta)$. Direct differentiation shows that a zero-flux solution of \eqref{bvp} is proportional to
\[
 x^{\eta/2}J_{-\nu}(k x^\beta),\qquad k=\sqrt\mu/\beta .
\]
Its power expansion at zero starts with a nonzero constant plus $O(x^{1+\eta})$, so the flux vanishes. This solution exhausts the zero-flux subspace: on a sufficiently small interval it is nonzero, and reduction of order gives a second solution proportional to $f_0(x)\int^x t^{\eta-1}/f_0(t)^2\dd t$. Its leading nonconstant term is proportional to $x^\eta$ (since $\eta\ne0$), and its flux has a nonzero limit. More directly the second-solution flux is $1/f_0(x)$ plus $x^{1-\eta} f_0'(x)\int^x t^{\eta-1}/f_0(t)^2\dd t$: the latter tends to zero because the first flux is $O(x)$ and the integral is $O(1+x^\eta)$ with $\eta>-1$. This excludes the unwanted branch even at singular endpoints. The condition at one becomes $J_{-\nu-1}(k)=0$ by the derivative recurrence \cite{dlmf}. Conversely every positive root gives an $L^2$ solution obeying both boundary conditions and hence a genuine eigenfunction. The positive roots for fixed order have asymptotic spacing $\pi$, with $k_n\sim\pi n$ \cite{dlmf}. Any finite root-index shift or exceptional positive eigenvalue does not affect the asymptotic. Thus the singular values of the scaled kernel are asymptotic to
\[
 \sqrt{1+\eta}\frac{|\eta|}{\beta^2 k_n^2}.
\]
Summation of their squared tails yields the stated result.
\end{proof}

\paragraph{Exact special case.}
For $\eta=-1/3$, set $x=v^3$ in the kernel on $(0,1)$, again with the square-root Jacobian. It becomes $\sqrt6\min(v,w)$, the elementary Green kernel for the negative second derivative with Dirichlet at zero, Neumann at one. Consequently $s_n=\sqrt6/[\pi^2(n-1/2)^2]$ exactly, and $\sum_n s_n^2=1$ by the fourth reciprocal half-integer sum. This validates both endpoints and the leading coefficient without using Bessel asymptotics in this case. The exponent and constant are for a fixed nonproduct rate ratio, not a uniform simultaneous approach to $b=2a$.
\section{Actual two-leg hard-band loss}
The Fourier transform of \eqref{target} on the two ordered sectors gives the joint probability density
\begin{equation}
 |\widehat\Psi(x,y)|^2=\frac{b}{2a}C_a(x)C_a(y)
           \frac{(x+y)^2+4a^2}{(x+y)^2+b^2},
 \qquad C_a(x)=\frac{a}{\pi(a^2+x^2)} .
 \label{spectral}
\end{equation}
For example the amplitude is $c/(2\pi)$ times
$(1/(a+ix)+1/(a+iy))/(b+i(x+y))$; Fourier sign changes have no effect on the density. The formula is normalized since the sum of two independent Cauchy variables of scale $a$ has scale $2a$, and direct integration of the ratio under that density gives $2a/b$. For each fixed $y$ the ratio tends to one as $|x|\to\infty$, and it is bounded uniformly in $x,y$ at the fixed rates. Dominated convergence, using the Cauchy marginal $\Pr(|x|>B)\sim 2a/(\pi B)$, gives the actual one-coordinate tail $b/(\pi B)$. The both-coordinate intersection has probability $O(B^{-2})$ by the same ratio bound. Therefore
\begin{equation}
 T_B=\int_{\{|x|>B\,\text{or }|y|>B\}} |\widehat\Psi(x,y)|^2\dd x\dd y
    \sim\frac{2b}{\pi B}.
 \label{hard}
\end{equation}
This leading relation was not assumed from independent marginal photons.

\section{Why the bandwidth and rank penalties add}
\begin{lemma}[Finite-rank discontinuity separation]
\label{finite}
At fixed $a,b>0$ there is a constant $C_{a,b}$ such that for all $B>0$ and every integer $r\ge1$,
\begin{equation}
 \left(\sqrt{e_{r+2}(A)}-C_{a,b}/B\right)_+^2
       \le e_r(A_B)\le e_r(A).
 \label{sandwich}
\end{equation}
\end{lemma}
\begin{proof}
The kernel's temporal-axis discontinuity is exactly removed by the rank-one operator $R$ with kernel
\[
 R(t,u)=c\,e^{-a(t+u)}\mathbf1_{t>0}\mathbf1_{u>0}.
\]
Indeed both boundary traces match $\Psi(0^+,u)=c e^{-au}$ and its transpose. Put $G=A-R$. Its kernel is continuous across the temporal axes (zero trace) and across the diagonal. Inside either positive ordered sector it is a linear combination of exponentials. The first distributional derivatives are therefore the ordinary piecewise first derivatives, with no boundary delta at the axes or the diagonal. They lie in $L^2(\R^2)$: for the cascade term the derivative is a constant multiple of $\Psi$ on each sector, and the rank-one interior derivative is exponentially integrable, with the axis deltas canceled. This can equivalently be verified by integrating by parts against a smooth compact planar test and canceling matching traces. Direct integration on the two ordered sectors also gives\[\|\partial_t G\|_2^2=\|\partial_u G\|_2^2=\frac{(a+b)(2a-b)^2}{2(2a+b)}.\]

Plancherel in each coordinate then gives
\[
 \|(I-P_B)G\|_\HS\le B^{-1}\|\partial_t G\|_2,qquad
 \|G(I-P_B)\|_\HS\le B^{-1}\|\partial_u G\|_2.
\]
In particular $\|G-P_B G P_B\|_\HS\le C_{a,b}/B$ by triangle inequality and projection contraction. Meanwhile $F_B=R-P_B R P_B$ has rank at most two. We have the exact decomposition
\[
 A=A_B+F_B+(G-P_B G P_B).
\]
Add $F_B$ to the best rank-$r$ approximant of $A_B$; its rank is at most $r+2$, and its Hilbert--Schmidt residual for $A$ is bounded by $\sqrt{e_r(A_B)}+C_{a,b}/B$. Rearranging gives the lower inequality. The upper follows from projecting the best rank-$r$ approximation of $A$. No estimate of a particular approximate Schmidt vector, nor independence of the two losses, is required.
\end{proof}

\begin{theorem}[Sharp joint crossover]
For fixed $a,b>0$ with $b\ne2a$, along every limit $B\to\infty$, $r\to\infty$,
\[
 1-P_{B,r}=\frac{2b}{\pi B}
       +\frac{16\eta^2}{3(1+\eta)^3\pi^4 r^3}
       +o(B^{-1}+r^{-3}).
\]
In particular the sum of both leading coefficients is necessary at $r\asymp B^{1/3}$ in fixed rate units. If $b=2a$ and $r\ge1$, $1-P_{B,r}=T_B$ exactly, with the same bandwidth asymptotic.
\end{theorem}
\begin{proof}
Let $E_r=e_r(A)\sim c_\eta r^{-3}$ by Theorem~\ref{rank}. From \eqref{sandwich}, using $(\sqrt E-d)_+^2\ge E-2d\sqrt E$ for all $d\ge0$, we obtain
\[
 0\le E_r-e_r(A_B)
 \le E_r-E_{r+2}+2C_{a,b}B^{-1}\sqrt{E_{r+2}}
 =o(r^{-3})+O(B^{-1}r^{-3/2}).
\]
The last expression is $o(r^{-3}+B^{-1})$ along every joint limit, not just when the two leading terms are comparable. Combining with \eqref{loss} and \eqref{hard} proves the result. At $b=2a$ the entire target is $R$, and projection preserves rank one, proving the exact special case.
\end{proof}

The physical interpretation is a separation of two distinct mechanisms. The hard band primarily pays the missing one-sided temporal edge; that edge is a finite-mode term. The rank cost primarily comes from the interior cusp on the coincidence diagonal, which remains after removing the one-sided axis trace. The finite-rank correction prevents the missing bandwidth from substantially reducing the leading rank cost even when their raw Hilbert--Schmidt errors are of equal order. This resolves the crossover beyond the elementary maximum/sum bounds.

For illustration fix $b=a$ (thus $\eta=-1/2$). The rank coefficient is $8\sqrt2/(3\pi^4)\simeq0.0387$ and the bandwidth coefficient is $2a/\pi$. Equal leading contributions occur at\[r^3\sim\frac{4\sqrt2 B}{3\pi^3a}.\] When resources are balanced each leading contribution must be at most half the desired total infidelity. This is a normalization illustration, not a measured laboratory feasibility claim. No detector noise, finite pulse horizon, arbitrary offset carriers, additional unobserved channel, mirror delay, or heralding efficiency is inferred. The hard-band projection on the full real time axis is essential, and the rates are held fixed. A true finite-horizon practical preparation or a different physical constraint would require a new analysis.

\section{Conclusion}
The optimal unlimited-resource target and the Schmidt decomposition itself are known tools. For the specified cascade we have obtained the exact asymptotic temporal-mode tail, the true jointly projected hard-band probability, and their additive joint sharp limit. The result answers a resource-allocation question: bandwidth cannot substitute for missing time-mode rank at leading order except in the literal product case. The argument works on the normalized two-photon amplitude rather than on marginal spectral acceptance, and is independent of numerical mode truncation. We do not assert general delayed-waveguide capture or a universal two-photon theorem.

\paragraph{Data availability.} No new empirical data are used. The manuscript source and supplementary diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}